\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[left=1.02in,right=1.02in,top=.90in,bottom=.91in,headheight=15pt,headsep=13pt]{geometry}
\usepackage{graphicx,fancyhdr,titlesec,caption}
\usepackage{xcolor}
\definecolor{ink}{HTML}{18363C}
\definecolor{teal}{HTML}{086A64}
\definecolor{quiet}{HTML}{4C6368}
\titleformat{\section}{\Large\normalfont\bfseries\color{ink}}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\normalfont\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .7ex minus .3ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .5ex minus .3ex}{.65ex}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Three-site dissipation and Gibbs stationarity on the Heisenberg ring},pdfauthor={Mark Gladden - Astra models},pdfsubject={Local Lindblad generators and finite-volume Gibbs states}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\NN}{\mathcal L}
\newcommand{\D}{\mathcal D}
\newcommand{\op}{\mathrm{op}}
\newcommand{\SU}{\mathrm{SU}}

\allowdisplaybreaks[1]
\title{Three-site dissipation and Gibbs stationarity\\on the Heisenberg ring}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
\begingroup\raggedright
{\small\sffamily\bfseries\color{teal} MATHEMATICAL PHYSICS\par}
\vspace{6pt}
{\fontsize{24}{27}\selectfont\bfseries\color{ink}Three-site dissipation and Gibbs\\stationarity on the Heisenberg ring\par}
\vspace{7pt}
{\large Mark Gladden - Astra models\par}\vspace{2pt}
{\small\sffamily\color{quiet} EQP.ai research laboratory\par}
\endgroup
\vspace{6pt}{\color{teal}\hrule height .7pt}\vspace{2pt}
\begin{abstract}
Consider the thermal state of the periodic spin-one-half XXX chain. Suppose that each Lindblad jump acts on at most three consecutive spins and that the coherent Hamiltonian is a sum of terms on such intervals. On each fixed ring of at least sixteen spins, stationarity forces every jump to be a scalar multiple of the identity at every positive inverse temperature outside a discrete exceptional set. Neither symmetry nor detailed balance is assumed of the generator. There is a high-temperature interval common to all these ring sizes. For each allowed generator and each inverse temperature in that interval, there is a Hermitian observable of norm at most one, supported on at most seven consecutive spins, whose absolute instantaneous drift is at least a constant times the sixth power of inverse temperature times the mean centered noise strength. Neither the endpoint nor the constant is evaluated. The proof distinguishes all thirty-nine independent noise directions left by symmetry and translation using the first seven Taylor coefficients of local expectations.
\end{abstract}
\section{Stationarity with a support constraint}
A single Pauli $X$ jump preserves the maximally mixed state. Can a collection of noisy operations on triples, assisted by coherent operations on triples, still preserve the Gibbs state of the Heisenberg ring as soon as the temperature becomes finite? The difficulty is cancellation: no individual bath term need fix the target, nor need it respect a symmetry of the exchange interaction. We test only stationarity of the \emph{sum}, not reversibility, convergence or uniqueness of an equilibrium.

An earlier fourteen-site conserved-observable calculation for this same model already excludes general complex three-site noise, even with an arbitrary global coherent Hamiltonian, for $N\ge25$ and $0<|\beta|\le10^{-13}$.\footnote{Earlier unpublished calculation of the EQP AI research program. We distinguish its scope here; the proof below does not use its witness or its estimates.} High-temperature impossibility itself is therefore not the distinction. Under the stronger restriction on the coherent term we reach generic temperature on each ring, include $16\le N\le24$, and detect high-temperature drift using only width seven. The common interval proved here has no evaluated endpoint to compare with the earlier one. Without the support restriction our averaging argument need not eliminate the coherent term.

The pair-local rigidity theorem of Gladden \cite[Theorem 1 and Corollary 1]{Pair} concerns generic \emph{inhomogeneous Hamiltonians} on open chains at a fixed temperature. For consecutive triples on rings, the closer result is \cite[Theorem~3.1, Eq.~(3.2)]{Triple}: at fixed $\beta>0$ and $N\ge72$, the only stationary signed local maps for generic inhomogeneous nearest-neighbor Hamiltonians are multiples of the Hamiltonian commutator. That theorem expressly excludes any assertion of genericity within symmetry-restricted families; in particular it does not establish rigidity for the fixed XXX interaction. Here genericity concerns one scalar temperature at a \emph{fixed} highly symmetric Hamiltonian, and triples may act. In the opposite direction, the exact Gibbs samplers of Chen, Kastoryano and Gily\'en \cite{CKG} allow quasi-local jumps with tails. A strict cutoff is a different constraint. Aguilar \cite[Eq.~(2) and Theorem~1]{Ag} confines dissipation to a single proper subsystem. Here overlapping triples may cover the whole ring, and cancellation between their terms is allowed. Bairey et al.\ \cite[Sec.~II]{Bairey} use local probe expectations to constrain general complex jump coefficients; da Silva Souza and Iemini \cite[Sec.~II]{DSI} test feasibility by the null space of a global residual matrix. Neither test determines its rank on the prescribed thermal curve without a witness.

\subsection*{Setup and result}
Use $X,Y,Z$ for the usual Pauli matrices and label sites by $\mathbb Z/N\mathbb Z$. Write $h_{ij}=X_iX_j+Y_iY_j+Z_iZ_j$ and
\[
 H_N=\sum_i h_{i,i+1},\qquad \rho_{N,\beta}=e^{-\beta H_N}/\Tr(e^{-\beta H_N}).
\]
On the $2^N$-dimensional spin space consider generators of the form
\begin{equation}
 \NN(\rho)=-i[K,\rho]+\sum_\alpha\D_{L_\alpha}(\rho),\qquad
 \D_L(\rho)=L\rho L^\dagger-\tfrac12\{L^\dagger L,\rho\}.
 \label{gen}
\end{equation}
Each $L_\alpha$ acts on an interval $I_\alpha$ of length at most three. The Hermitian $K$ is a sum of Hermitian operators with the same interval restriction. Neither coefficient sizes nor dependence on $N,\beta$ are constrained. Rates are included in the jumps. On an interval of $r$ sites let $\operatorname{tr}_r=2^{-r}\Tr$, and $\widetilde L=L-\operatorname{tr}_r(L)I$. Define
\begin{align}
 \eta(\NN)&=\frac1N\sum_\alpha \operatorname{tr}_{|I_\alpha|}(\widetilde L_\alpha^\dagger\widetilde L_\alpha),\label{eta}\\
 \epsilon_7(\NN,\rho)&=\sup_{\substack{O=O^\dagger,\ \|O\|_{\op}\le1\\ O\text{ supported on an interval of length }\le7}}
 |\Tr(O\NN(\rho))|.\label{eps}
\end{align}
The trace in \eqref{eta} is unchanged by identity padding. In fact $N\eta=-d^{-2}\Tr_{\rm super}\NN$, where $d=2^N$ and the supertrace is the trace on the space of $d\times d$ matrices. The supertrace of $A(\cdot)B$ is $\Tr(A)\Tr(B)$, so each dissipator contributes $|\Tr L|^2-d\Tr(L^\dagger L)$ and a commutator contributes zero. Thus $\eta$ is independent of the chosen jump representation and is zero exactly when every centered jump is zero.

\begin{theorem}\label{main}
For each $N\ge16$ there is a discrete subset $E_N$ of the real line such that if $\beta>0$, $\beta\notin E_N$, and $\NN(\rho_{N,\beta})=0$, then $\eta(\NN)=0$. There exist $c,\beta_0>0$, independent of $N\ge16$, such that
\[
 \epsilon_7(\NN,\rho_{N,\beta})\ \ge\ c\,\beta^6\eta(\NN)
 \qquad (0<\beta<\beta_0).
\]
The latter conclusion holds whether or not the state is stationary.
\end{theorem}
When $\eta=0$, only a commutator is left in \eqref{gen}; stationarity permits a Hamiltonian commuting with the target. The theorem does not require this Hamiltonian to vanish. A zero of our determinant is only a failure of the test. In particular we do not assert the existence of a bath at positive exceptional temperatures. The union of these exceptional sets over $N\ge16$ is at most countable.

The proof separates three issues. Symmetries remove coherent controls without destroying the trace of positive noise. A thermal matrix of size $39$ then detects every remaining direction using local probes. Its determinant first has a nonzero coefficient at degree $143$, but the worst pole of its inverse has order at most six. The latter order, together with a volume-independent bound on a seventh-order remainder, controls the drift.

\section{Reduction to a real space of noise coefficients}
Write a centered local jump as $\sum_s \ell_s P_s$ in the nonidentity three-site Hermitian Pauli basis, orthonormal for $\operatorname{tr}_3(A^\dagger B)$. Centering loses no generality: for $L=A+zI$, the cross terms in $\D_L$ are $[\bar z A-zA^\dagger,\rho]/2$, a coherent term on the same interval. The coefficient matrix $C_{st}=\sum_\alpha \ell_{\alpha s}\overline{\ell_{\alpha t}}$ of a collection of centered jumps is positive semidefinite.

Average generators over translations, reflection, global $\SU(2)$ rotations and spin reversal $\Theta=(iY)^{\otimes N}\mathsf K$, where $\mathsf K$ is complex conjugation in the $Z$ basis. These operations preserve $\rho_{N,\beta}$. Under an antiunitary $S$ a conjugated generator is again complex-linear: its jumps become $SL_\alpha S^{-1}$ and its coherent operator becomes $-SKS^{-1}$. No time-reversibility of the original bath is assumed. Every conjugate preserves the centered norms in \eqref{eta}. Convex averaging may be done directly on positive noise matrices, so the average has the original $\eta$. It fixes the target if the original does. More generally, its drift on any fixed Hermitian local probe is an average of original drifts on probes of equal norm and width. The antiunitary complex conjugates each trace, which does not affect the real expectation.

Embed every jump and coherent term on some triple by padding with identities. After translation averaging the generator is the sum over translates of one triple density whose Gorini--Kossakowski--Sudarshan (GKS) coefficient matrix we again call $C$. It is positive and $\Tr C=\eta$. Take the remaining averages on this density; a translated reflection acts on it by reversal of the three positions. The invariant Hermitian scalar operators on the triple have basis
\[
 I,\quad h_{12},\quad h_{23},\quad h_{13},\quad
 \chi=\sum_{abc}\varepsilon_{abc}\sigma_1^a\sigma_2^b\sigma_3^c.
\]
Indeed the three spins decompose as $V_{3/2}\oplus 2V_{1/2}$, giving commutant dimension five, and the displayed scalars are independent by their Pauli coefficients. Spin reversal sends each spin to its negative. Its extra coherent minus sign removes every pair term. Reversal of the interval removes $\chi$. No coherent commutator survives the complete average.

\subsection*{All invariant coefficients, including the imaginary part}
Index a three-site string $P_s$ by $s=\sum_{j=0}^2 a_j4^j$, $a_j=0,1,2,3$ for $I,X,Y,Z$. Let $w(s)$ count the nonidentity factors. Write $s^R$ for the reversal of all three slots, including identities (for example, $XII$ becomes $IIX$). Let $R_a$ be the derivation on strings induced by the infinitesimal rotation $\sigma^b\mapsto\sum_c\varepsilon_{abc}\sigma^c$. Each $R_a$ is real skew-symmetric. The whole invariant Hermitian space is cut out by
\begin{equation}
 [C,R_a]=0,\qquad C_{st}=C_{s^Rt^R},\qquad
 C_{st}=(-1)^{w(s)+w(t)}\overline{C_{st}},\quad 1\le s,t\le63.\label{eqs}
\end{equation}
In particular the real symmetric part couples like weight parity, and the imaginary skew part couples opposite weight parity. Table~\ref{mult} gives the count in each spin representation. To derive it, weight two consists of the two adjacent pairs exchanged by reflection (one copy of each $j=0,1,2$ for each reflection sign) and the outer pair (even $j$ symmetric, odd $j$ antisymmetric). Weight one has two even-reflection vectors and one odd-reflection vector. At weight three couple the outer spin-one factors first. Their $J=0,2$ sectors are reflection-even and $J=1$ is reflection-odd; tensor each with the middle spin one. These exhaust the centered strings. All these integer-spin representations have a real form with scalar commutant. For each $j$ and each reflection sign the symmetric count is $m_e(m_e+1)/2+m_o(m_o+1)/2$, the skew cross count is $m_e m_o$.
\begin{table}[ht]
\centering\small
\begin{tabular}{c rrrr rr}
\toprule &\multicolumn{4}{c}{Multiplicity by weight and reflection} &\multicolumn{2}{c}{Independent coefficients}\\
Spin & $e,+$ & $e,-$ & $o,+$ & $o,-$ & real & imaginary\\\midrule
0 &2&1&0&1&5&1\\
1 &1&2&4&2&17&8\\
2 &2&1&1&1&6&3\\
3 &0&0&1&0&1&0\\\midrule
&&&&Total&29&12\\\bottomrule
\end{tabular}
\caption{Reflection separates copies of the same spin. The twelve imaginary directions cannot be discarded by imposing Hermiticity.}\label{mult}
\end{table}

\subsection*{Translations and the trace}
Let $C^{(0)},\ldots,C^{(40)}$ denote the real basis fixed explicitly in Appendix~\ref{coords}. The trace of local noise survives projection onto its translated global action. To see the projection, replace each ordered pair of nonidentity strings in a local matrix by its common translation class. Strip simultaneous leading identities from the two strings and ignore simultaneous trailing ones. Add coefficients of like pairs, keeping their complex phase. Every anchored pair describes an orbit of distinct global pairs. For $N\ge16$ its complement contains a unique gap of length at least $N-3$, so no cyclic identifications other than these can occur. A zero in this map gives a zero global GKS matrix.

In these coordinates the kernel is spanned by
\begin{equation}
 C^{(8)}-\tfrac12C^{(0)},\qquad C^{(32)}-C^{(29)}.\label{ker}
\end{equation}
Both identities can be tested entrywise after the stripping operation. The first compares middle-site and outer-site isotropic noise. The second is an imaginary coefficient shifted on an overlapping bond. The matrix with the anchored columns has rank $39$ over the rationals (the finite check below gives the algorithm). Alternatively, once both identities are known, the rank of the thermal matrix in Lemma~\ref{finite} gives the opposite inequality, since it factors through this projection. Drop columns $8,32$ and use the surviving ordinals in increasing order. Let $x\in\mathbb R^{39}$ be the coefficients after this replacement. The differences \eqref{ker} have zero trace, hence
\[
 \eta=t\cdot x,\qquad t_g=\Tr C^{(g)},\qquad
 \|t\|_1=60,
\]
with $g$ over the retained ordinals. Positivity applies to the initial $C$, not to the representative $x$ after quotienting.

\section{A finite thermal matrix}
For each retained column let $\D_{g,i}$ be its dissipative map on the triple starting at $i$ (a basis column need not itself be positive). Let the $39$ probes $O_r$ be the Pauli words of Appendix~\ref{coords} at a fixed origin, and define
\begin{equation}
 M_N(\beta)_{rg}=\frac{\Tr(e^{-\beta H_N}Q_{rg})}{\Tr e^{-\beta H_N}},\qquad
 Q_{rg}=\sum_i\D_{g,i}^\dagger(O_r).\label{matrix}
\end{equation}
A summand vanishes on a disjoint probe. Each remaining summand is supported on an interval of length at most $7+3-1=9$, although different summands may live on different intervals. The drift vector of the averaged generator is $M_N(\beta)x$. In particular
\begin{equation}
 \epsilon_7(\NN,\rho_{N,\beta})\ge\|M_N(\beta)x\|_\infty.\label{convex}
\end{equation}

\begin{lemma}[Exact finite calculation]\label{finite}
At $N=16$ write $P(z)=\sum_{k=0}^6 M_kz^k$ for the degree-six Taylor truncation of \eqref{matrix}. Formal unit-pivot elimination and common-factor division give pivot orders $0,1,2,4,5,6$ of multiplicities $2,4,6,10,15,2$. In the row and column conventions above, every analytic matrix $M=P+O(z^7)$ satisfies
\begin{equation}
 \det M(z)=-\frac{2^{178}}{3^{28}5^2}\,z^{143}+O(z^{144}),\qquad
 z^6 M(z)^{-1}\ \text{extends analytically at zero}.\label{minor}
\end{equation}
For the $39^2$ operators $Q_{rg}$ the maximum sum of absolute Pauli coefficients is $544$.
\end{lemma}

\begin{proof}
We give a reproducible exact calculation. Form the adjoint on each local Pauli word $P_u$, $0\le u\le63$, by the rule
\begin{equation}
 \D_g^\dagger(P_u)=
 \sum_{st}C^{(g)}_{st}\big[P_tP_uP_s
 -\tfrac12(P_tP_sP_u+P_uP_tP_s)\big].\label{adj}
\end{equation}
In single-site multiplication the product word has index $a\mathbin{\mathrm{xor}}b$. The phase is $1$ for an identity or equal letters, $i$ for $(X,Y),(Y,Z),(Z,X)$ and $-i$ for the reversed pairs. Multiply phases sitewise. Insert the transfer \eqref{adj} on the input triple of $O_r$ and leave outside factors untouched, then add all translates before taking an absolute coefficient sum. This yields the stated maximum. For example $C^{(0)}$ is diagonal on the six outer-site single-spin strings with coefficient one, maps $XII$ to $-4XII$ in the adjoint, and has trace six. After summing its translates each site carries two copies of the three single-spin jumps. Thus on the first probe one gets $Q_{0,0}=-16X_0X_1$. Since $\operatorname{tr}_{16}(X_0X_1H_{16})=1$ and $\operatorname{tr}_{16}(H_{16})=0$, the corresponding entry begins at $16\beta$, not at order zero. By contrast some imaginary columns act nontrivially even on the infinite-temperature state. The separation of all columns requires more than a first derivative.

For each Pauli word $W$ that occurs, including $I$, define
\[
 c_k(W)=\frac{(-1)^k}{k!}\operatorname{tr}_{16}(WH_{16}^k),\quad z_k=c_k(I),\quad
 d_k(W)=c_k(W)-\sum_{j=1}^kz_jd_{k-j}(W).
\]
This is formal division by the partition series with constant one. There are $1{,}218$ queried words including $I$. A short way to get all needed unnormalized moments is to multiply the $48$ bond Paulis up to $H_{16}^3$, accumulating coefficients of identical words. Put $a=\lfloor k/2\rfloor$, $b=k-a$. For each $U$ in $H_{16}^a$ look up $V=U\mathbin{\mathrm{xor}}W$ in $H_{16}^b$. Multiply the two coefficients and the phase of $UV$. Their sum is the coefficient of $W$ in $H_{16}^k$. The absolute sum before cancellation is at most $48^k$, so signed 64-bit integers suffice through $k=6$. Using rational arithmetic after division by $k!$ gives
\[
 (M_k)_{rg}=\sum_W[W]Q_{rg}\, d_k(W).
\]
This calculates seven complete $39$ by $39$ rational arrays, not just a modular rank. Appendix~\ref{pivots} specifies every pivot in their elimination.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/pivot-orders.pdf}
\caption{Exact pivot counts from the $N=16$ series elimination. The sum of the orders, $143$, governs the determinant. The largest single order, $6$, bounds the inverse pole. No pivot first appears at order three.}\label{fig:order}
\end{figure}
For clarity, elimination is over truncated power series, not numerical matrix inversion. Starting with the active block at level $v=0$, increase $v$ and divide the entire active block by $z$ if its constant part vanishes. Otherwise isolate the indicated scalar unit $a(z)$ and form the Schur complement $D-ca^{-1}b$ of $\left(\begin{smallmatrix}a&b\\c&D\end{smallmatrix}\right)$. Remove the isolated row and column in stable order. The inverse series of $a$ has coefficients $u_0=1/a_0$ and $u_k=-\sum_{j=1}^k a_j u_{k-j}/a_0$. Carry only terms through $6-v$. Record the pivot as $z^v$ times a unit. In the full matrix all steps are invertible analytic row and column operations apart from these explicit factors: before eliminating the next pivot the active block is $z^v$ times the displayed rescaled block, so off-diagonal elimination uses only unit denominators. For example the operations subtract $(c/a)$ times the pivot row from the lower rows and $(b/a)$ times its column from the remaining columns. The common factor $z^v$ cancels in these ratios. An entrywise uncertainty $O(z^7)$ remains $O(z^{7-v})$ after rescaling and is unaffected in order by a unit Schur step. Since every recorded $v$ is at most six, no leading pivot depends on that uncertainty.

The resulting diagonal entries are units times $z^{v_j}$, up to analytic invertible changes of coordinates. The signed product of leading coefficients in Appendix~\ref{pivots} gives \eqref{minor} since $\sum v_j=143$. The largest $v_j$, not their sum, bounds the inverse pole order. This also proves the claim for $P$ itself.
\end{proof}

\begin{lemma}[Finite-order stabilization]\label{volume}
The first seven Taylor matrices of $M_N$ agree with those at $N=16$ for every $N\ge16$.
\end{lemma}
\begin{proof}
For one Pauli term of one summand of $Q_{rg}$, mark its entire containing interval, of width at most nine. Give each exchange bond an independent variable. To compute a monomial coefficient in the normalized expectation, all bond variables outside its multiset can first be set to zero. If any component of the resulting bond support is disjoint from the marked interval and disconnected from it, its exponential trace factors from both numerator and denominator. The expectation then does not depend on that component's variables, so the coefficient is zero. This argument uses commuting factors only on disjoint tensor factors, not on overlapping bonds.

For a remaining degree-$k$ monomial, the union of its marked interval and its distinct bonds is connected and adds at most $k$ sites. Thus through order six the union lies in a segment of at most $15$ sites. On a ring of $N\ge16$ it lifts uniquely to the line relative to the marked interval. Conversely each such connected marked configuration on the line embeds without an extra identified site or bond. All normalized traces on these supports are unchanged by tensoring with outside identities. The translates of triples that meet an original probe are likewise the same finite list relative to it on each of these rings. Summing the multivariate coefficients after setting the couplings equal proves the statement.
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/support-lift.pdf}
\caption{Why sixteen sites suffice in Lemma~\ref{volume}. One possible arrangement is drawn with its growth to the right; the argument only uses total width. A triple meeting a seven-site probe adds at most two sites, and six exchange bonds add at most six more. An open circle denotes a site outside the indicated interval, not a zero coefficient.}\label{fig:width}
\end{figure}
For each finite $N$, \eqref{matrix} is real analytic on the entire real axis because the real partition function is positive. By Lemmas~\ref{finite} and~\ref{volume}, its determinant is not identically zero. Its real zero set $E_N$ is discrete. Outside it, stationarity forces $M_Nx=0$, whence $x=0$ and $\Tr C=\eta=0$. This proves the first assertion of Theorem~\ref{main}. Analyticity for separate finite rings does not yet yield a common interval.

\section{Uniform control near infinite temperature}
\begin{lemma}\label{polymer}
Set $u=e^{-2}/100$, $\tau=\log(1+u)$ and $r=\tau/3$. For Hermitian $B$ of norm at most one on an interval of length at most nine, its normalized thermal expectation is analytic for $|\beta|<r$ and bounded by $2/\tau$ there, uniformly over $N\ge16$.
\end{lemma}
\begin{proof}
Let $Z(\beta,t)=\operatorname{tr}_N\exp(-\beta H_N+tB)$. In the graph of interaction terms, connect distinct terms when their supports overlap. A bond has at most two bond neighbors and one source neighbor; the source $B$ has at most ten bond neighbors. Use as polymers the nonempty connected sets $E$ of distinct vertices. Define their activities as the normalized traces of all exponential words having exactly vertex set $E$, with the exponential factorials and couplings included. Words from different components commute and their normalized traces factor. For fixed component words of lengths $k_j$, the number of interleavings is $(\sum k_j)!/\prod k_j!$. Thus $Z$ equals the partition sum of collections of mutually nonadjacent disjoint polymers with these activities.

If $h_e$ denotes an interaction and $\theta_e$ its complex coupling, summing over positive multiplicities of each letter gives
\[
 |w_E|\le \prod_{e\in E}(e^{|\theta_e|\|h_e\|}-1).
\]
Indeed each ordered product is norm bounded by the product of its letter norms and summing over its arrangements cancels the exponential factorial. No reordering within an interacting component was made. Since $\|h_{i,i+1}\|=3$, we get $|w_E|\le u^{|E|}$ on $|\beta|\le r$, $|t|\le\tau$.

The number of connected sets of $m$ vertices through a fixed vertex is at most $40^{m-1}$: cover them by rooted plane trees with at most $4^{m-1}$ shapes and $10$ choices per edge. An incompatible polymer contains a vertex in the closed neighborhood of a vertex of $E_0$. Therefore
\[
 \sum_{E\not\sim E_0}|w_E|e^{2|E|}
 \le |E_0|\frac{11ue^2}{1-40ue^2}=\frac{11}{60}|E_0|.
\]
The abstract polymer theorem of Koteck\'y and Preiss \cite{KP}, in the anchored form of \cite[Theorem 2]{MM}, applies with both size functions $|E|$. It gives zero-freeness and an absolute sum at most one for all clusters incompatible with the singleton source. In $\log Z(\beta,t)-\log Z(\beta,0)$ the only surviving terms involve a polymer containing the source; at $t=0$ such activities vanish. All source-free cluster terms agree at $t$ and zero, since the activities of their polymers do not depend on $t$. The source-containing terms are included in the anchored sum. On the stated bidisk the logarithmic difference is therefore bounded by one, independently of volume. Duhamel differentiation under the finite-dimensional trace and cyclicity give
\[
 \left.\partial_t\log Z(\beta,t)\right|_{t=0}
 =\frac{\Tr(Be^{-\beta H_N})}{\Tr(e^{-\beta H_N})}.
\]
Cauchy's estimate on $|t|=\tau/2$ gives the claim.
\end{proof}

The Pauli coefficient bound $A=544$ from Lemma~\ref{finite} holds for all $N\ge16$: all terms before aggregation lie within the probe enlarged by two sites on each side, an interval of length at most eleven. Distinct strings there remain distinct under embedding. Each individual Pauli term fits one interval of width at most nine, so Lemma~\ref{polymer} bounds each entry of $M_N$ by $2A/\tau$. By scalar Cauchy estimates and a geometric tail sum, then summing over the $39$ columns in a row, we have for the induced infinity norm
\[
 \|M_N(\beta)-P(\beta)\|_\infty\le D|\beta|^7,\qquad
 D=\frac{156A}{\tau r^7},\qquad |\beta|\le r/2.
\]
Here $P$ is a single fixed matrix polynomial by Lemma~\ref{volume}. From \eqref{minor} for $M=P$ there are numbers $b,B_0>0$ such that $P$ is invertible on $0<\beta\le b$ and $\|P(\beta)^{-1}\|_\infty\le B_0\beta^{-6}$. Choose
\[
 0<\beta_0<\min\{r/2,b,(2B_0D)^{-1}\}.
\]
Then $\|P^{-1}(M_N-P)\|_\infty<1/2$ and a Neumann series bounds $\|M_N^{-1}\|_\infty\le2B_0\beta^{-6}$ on the common interval. Now $\eta\le60\|x\|_\infty$ and \eqref{convex} give the second part of Theorem~\ref{main} with $c=1/(120B_0)$.

The analyticity radius $r\simeq0.000450813$ is not an evaluated obstruction interval. Neither $B_0$ nor the final shrinkage has been evaluated. The inverse estimate concerns the entire real coefficient space, not the least drift on its positive cone, so it does not prove an optimal exponent there. Since the test concerns an instantaneous derivative, it supplies no mixing-time or steady-state distance bound without further assumptions.

\appendix
\section{Coordinates and probes}\label{coords}
Here is a compact specification of all $41$ matrices in the finite calculation, requiring only the solution of the linear equations \eqref{eqs}. In the first $29$ slots use the real entry $\Re C_{st}$ and in the last $12$ use the imaginary entry $\Im C_{st}$. The pairs $(s,t)$ for the slots, in order within each row, are:
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule Slot & Coordinate pairs\\\midrule
0--4 & $(3,3)\quad (3,12)\quad (3,46)\quad (3,48)\quad (3,58)$\\
5--9 & $(3,63)\quad (11,14)\quad (11,44)\quad (12,12)\quad (12,46)$\\
10--14 & $(12,63)\quad (14,14)\quad (14,44)\quad (14,50)\quad (15,15)$\\
15--19 & $(15,34)\quad (15,51)\quad (15,60)\quad (30,54)\quad (35,35)$\\
20--24 & $(35,50)\quad (39,39)\quad (39,54)\quad (47,47)\quad (47,59)$\\
25--28 & $(47,62)\quad (51,51)\quad (59,59)\quad (63,63)$\\
29--32 & $(3,9)\quad (3,33)\quad (3,36)\quad (9,12)$\\
33--36 & $(14,31)\quad (14,55)\quad (14,61)\quad (15,39)$\\
37--40 & $(15,45)\quad (15,57)\quad (31,50)\quad (39,51)$\\\bottomrule\end{tabular}
\end{center}
For $C^{(g)}$ impose value one at slot $g$ and zero at every other slot. These data select the ordered basis, not just its span. One can implement \eqref{eqs} by setting the integer-spin rotation on the $j$th letter equal to $\sigma^b\mapsto\sum_c\varepsilon_{abc}\sigma^c$ and adding over positions. An exact way to verify uniqueness is to check the $41$ sparse solutions against the equations and the $41$ by $41$ slot identity. This gives $41$ independent solutions in a space of dimension $41$ by Table~\ref{mult}. The accompanying data provide the sparse entries and all $41\cdot64$ adjoint transfers. As a further normalization control, the nonzero traces in the retained columns, given as (original ordinal, trace), are
\[
 (0,6),(11,12),(14,6),(19,6),(21,6),(23,12),(26,3),(27,6),(28,3)
\]

The input probes in row order, with $I$ denoting an idle site within the interval, are listed below. Translating the origin does not change any entry of \eqref{matrix}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule Rows & Pauli observables\\\midrule
0--5 & \texttt{XX\quad XIX\quad XXXX\quad XYXY\quad XXYY\quad XIIX}\\
6--11 & \texttt{XYIXY\quad XIYXY\quad XIXYY\quad XXIXX\quad XIYYX\quad XXIYY}\\
12--17 & \texttt{XYXXXY\quad XIIIX\quad XYXZYZ\quad XYZXYZ\quad XXXYXY\quad XIYIXY}\\
18--23 & \texttt{XXYXXY\quad XXYZYZ\quad XYIIXY\quad XIIYXY\quad XYIXXXY\quad XIIXXX}\\
24--29 & \texttt{XIXIXX\quad XXXXXX\quad XIIXYY\quad XIXIYY\quad XXXXYY\quad XXYYZZ}\\
30--35 & \texttt{XIXXIX\quad XIXYIY\quad XIYXIY\quad XXIIXX\quad XXXYYX\quad XXIIYY}\\
36--38 & \texttt{XXYXYX\quad XIYXXXY\quad XIXXYXY}\\\bottomrule\end{tabular}
\end{center}

\clearpage\section{Rational pivot record}\label{pivots}
The column number $j$ in the following record indexes the sorted list $0,\ldots,40$ \emph{with} $8,32$ \emph{deleted}, starting at zero. It is not the original basis ordinal. Rows are used in the displayed probe order. Each entry is $(j,a)$, where $a$ is the constant coefficient of the indicated pivot after removing its $z^v$. Each subsequent row and column is removed without reordering the survivors.
\begin{center}\small
{\renewcommand{\arraystretch}{1.15}\begin{tabular}{@{}ll@{}}\toprule Level $v$ & $(j,a)$ in order\\\midrule
0 & $(28,-16)\quad (29,-16)$\\
1 & $(2,-16)\quad (4,-8)\quad (5,8)\quad (18,8)$\\
2 & $(3,-4)\quad (7,-8)\quad (17,16)\quad (19,-16)\quad (23,32)$\\
 & $(25,-8)$\\
4 & $(1,8/3)\quad (6,64/3)\quad (8,-4)\quad (9,-32/9)\quad (10,8/3)$\\
 & $(12,-8/3)\quad (13,8/3)\quad (14,16/3)\quad (30,-32/3)\quad (31,8/3)$\\
5 & $(11,-16/45)\quad (15,32/3)\quad (20,-32/3)\quad (21,64)\quad (22,-32/3)$\\
 & $(24,-64/3)\quad (26,-112/3)\quad (27,256/21)\quad (32,320/3)\quad (33,-64/15)$\\
 & $(34,-2768/45)\quad (35,105472/519)\quad (36,-128/9)\quad (37,-2560/103)\quad (38,-64)$\\
6 & $(0,-8/45)\quad (16,32/3)$\\\bottomrule\end{tabular}}
\end{center}
When the constant block vanishes, divide every entry of the active block by one factor of $z$ and increment the level; repeat if the constant block still vanishes. The sign from bringing the chosen columns to the front over the entire calculation is $+1$. The seven Taylor arrays, sparse local matrices, and exact independently executable checks are supplied with the editable source. The finite calculation uses ordinary rational arithmetic; it is not a proof-assistant formalization.

\subsection*{Related methods and their scope}
Tupkary et al.\ \cite[Eq.~(40)]{Tup} minimize a weak-coupling thermalization residual over positive noise matrices of trace one on a specified bath contact. Their residual tests energy populations, rather than drift on short intervals for overlapping baths. Johnson, Ticozzi and Viola \cite[Sec.~2.2 and Theorems~7, 9]{JTV} describe the commutant structure of unital fixed points and characterize full-rank frustration-free stabilization. Here neither unitality nor stationarity of each local term is imposed. GNS detailed balance would entail covariance under the Gibbs modular group \cite[Theorem~2.9]{CM}; stationarity alone does not impose this covariance.

For the high-temperature expansion, Haah, Kothari and Tang \cite[Propositions~3.2 and~3.5]{HKT} obtain local expectations by differentiating the log partition function and show that disconnected cluster derivatives vanish. This explains why only connected supports enter. It does not determine whether the triple-noise directions are separated on the XXX ring, or the temperature dependence of the resulting local drift bound.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}